%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\input{governance.tex}
\hypersetup{
 pdftitle={Recovering the read cost of ordered linear computations from two-site tests},
 pdfauthor={Mingli Yuan},
 pdfsubject={math.CO, cs.IT. MSC2020 68Q25, 68R05, 94A17, 94B05},
 pdfkeywords={linear computations, limited memory, interval ranks, query complexity, linear codes}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\kk}{\mathbb K}
\newcommand{\cC}{\mathcal C}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\pin}{P}
\newcommand{\one}{\mathbf 1}
\newcommand{\toT}{\mathrel{\to_T}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\title{\vspace{-1.5em}Recovering the read cost of ordered linear\\computations from two-site tests}
\author{Mingli Yuan}
\date{December 23, 2026}
\begin{document}
\maketitle
\begin{abstract}
An ordered list of linear demands is served by scalar reads and free
linear operations. Each site has a prescribed number of storage slots
in addition to those required for the current demand. We prove that
the minimum read cost for every profile can be recovered by restricting
at most two sites to their required slots and giving all others
ample space. The recovered
data include the dimensions of intersections modulo intervening demands.
Two orders of the same four products have identical cut ranks of their
input records and identical one-site costs, yet require seven and eight
reads with two slots. Given the total rank, site dimensions, all cut ranks and one-site
costs, exactly $\binom{n-2}{2}$ further integer cost queries are necessary
in the worst case for $n\ge4$ sites of unrestricted width. At bounded
width, adaptive two-site tests suffice in $O(n\log n)$ queries.
\end{abstract}
\ReadClassification

\section{A difference of one read}\label{sec:intro}
Consider four labelled products over $\F_2$ on independent inputs
$x,z,y_1,\ldots,y_4$,
\[
 g_1=xy_1,\qquad g_2=zy_2,\qquad g_3=zy_3,\qquad g_4=(x+z)y_4.
\]
A read supplies one factor value, including $x+z$ if requested. Both factors
must be available at once. A product leaves the input workspace.
With two slots, each new right factor costs one read. A change of left
factor costs another. In the first order below, the middle two sites reuse $z$.
In the second order every consecutive pair changes its left factor.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{clccccc}
\hline
Order & Left factors & \multicolumn{5}{c}{Sites restricted to two slots}\\
\cline{3-7}
 & & None & 2 & 3 & 2 and 3 & All\\ \hline
 $A\ (1234)$& $x,z,z,x+z$&6&7&7&\textbf{7}&7\\
 $B\ (2413)$& $z,x+z,x,z$&6&7&7&\textbf{8}&8\\ \hline
\end{tabular}
\end{center}
\noindent
Positions refer to execution order, regardless of the gate labels.
The six independent input directions suffice with ample storage.
Restricting either middle position alone costs one extra read in both
orders. Restricting both reveals whether these losses coincide.

We ask how many such experiments determine the cost for \emph{every}
allocation of storage. The answer depends on what each experiment
reports and on the number of simultaneous demands at one position.
Even knowing every cut rank of the input records leaves this example
unresolved, as we show in Section~\ref{sec:cuts}.
\clearpage

\section{The model and the recovery theorem}\label{sec:model}
Let $V$ be a finite-dimensional space over a field $\kk$, and let
$D_1,\ldots,D_n\le V$ be an ordered list, $n\ge 2$. Put
\[
 h_t=\dim D_t,\quad V_{ij}=\sum_{t=i}^jD_t,\quad
 r(i,j)=\dim V_{ij},\quad R=r(1,n),\quad N=\sum_t h_t.
\]
The input is an unknown $\xi\in V^*$. For each $D_t$ fix a basis. Reading
$\xi(v)$ for a vector in the union of these bases costs one. At site $t$
the stored values must linearly determine $\xi|_{D_t}$. The workspace
holds at most $s_t=h_t+b_t$ scalars there, with $b_t$ a nonnegative
integer. Write $C(b)$ for the minimum total number of reads.

A schedule starts empty and is fixed independently of the input.
It may replace the stored list by linear combinations and discard
values for free. Each list entry is one scalar. No input-dependent
control state, output or auxiliary storage may carry information forward. Between
successive sites it may discard before loading. The capacity at a site
applies while serving that demand, including the values carried on from
it. The construction below fits the incoming list and all new reads
within the arriving capacity. The lower bound needs the capacity only
at the instant each demand is available. For a direct sum of input
spaces with separate demands and bases, we can also require that
combinations use only one summand at a time.

\smallhead{Tests.}
Let $\cI=\{2,\ldots,n-1\}$. Write $\pin(S)$ for the optimum when
$b_t=0$ for $t\in S\subseteq\cI$ and all other sites have ample capacity
($s_t=R$ suffices). Such a test still allows the whole current demand.
With ample capacity throughout, a basis of all demands suffices and is
necessary, so $\pin(\varnothing)=R$. Set $\pin_i=\pin(\{i\})$ and
$\pin_{ij}=\pin(\{i,j\})$, including $\pin_{ii}=\pin_i$.

\begin{theorem}[Recovery]\label{thm:recovery}
For $i,j\in\cI$ with $i\le j$ put
\begin{equation}\label{eq:K}
 K_{ij}=\dim\frac{V_{1j}\cap V_{in}}{V_{ij}}
       =r(1,j)+r(i,n)-r(i,j)-R.
\end{equation}
Then $K_{ij}=\pin_i+\pin_j-\pin_{ij}-R$. For every profile,
\begin{equation}\label{eq:cost}
 \boxed{\displaystyle
 C(b)=R+\max_{T\subseteq\cI}
 \left\{\sum_{i\in T}(K_{ii}-b_i)
             -\sum_{i\toT j}K_{ij}\right\},}
\end{equation}
where $i\toT j$ means consecutive elements in increasing order in $T$.
The empty choice contributes zero. For fixed $n$, two lists have the same
cost as a function of the extra capacities if and only if their $R$ and
$K$ agree.
\end{theorem}

The quotient in \eqref{eq:K} measures what the two overlapping portions
share beyond their common demands. In particular, the cost ignores
extra capacity at the first and last sites. To compare functions of
\emph{total} capacities we also specify the $h_t$.

The ability to read a demand basis is essential. For example, if the
only demand is the line generated by $x+y$ for independent $x,y$,
one direct read suffices. With access to raw coordinates alone and
ample storage, both coordinates must be read. For a single site in
the stated model the answer is simply $h_1$.
\clearpage
\section{The intervals of linear relations}\label{sec:intervals}
List the specified basis vectors as $v_1,\ldots,v_N$ in site order.
Within each site use any fixed order. The space of relations is
\[
 \cL=\bigl\{\alpha\in\kk^N:\textstyle\sum_u\alpha_u v_u=0\bigr\}.
\]
It has dimension $N-R$. Take a basis of $\cL$ minimizing the sum of
the distances between the first and last nonzero entries of its rows.
We recall the short argument behind this minimum-span construction
\cite{KS,Forney}. All positions in this argument are scalar positions
until we group them by site.

\begin{lemma}[Endpoints]\label{lem:end}
The first positions of the rows are distinct, and so are the last
positions. Replace each pair by its two site indices $[a,c]$, keeping
multiplicities. We have $a<c$ and
\begin{align}
 \#\{[a,c]:i\le a<c\le j\}
   &=\sum_{t=i}^j h_t-r(i,j),\label{eq:contained}\\
 \#\{[a,c]:a<i\le j<c\}&=K_{ij}.\label{eq:through}
\end{align}
\end{lemma}
\begin{proof}
If two rows start together, use the one ending earlier to clear
the first entry of the other, breaking ties arbitrarily. The replacement
preserves a basis and shortens the row. Reversing the order treats the
last positions. A relation inside one site would contradict independence
of its specified basis.

The extreme entries of any nonempty combination with nonzero
coefficients survive. Hence the rows entirely in $[i,j]$ form a basis
of the relations supported there. Rank-nullity gives
\eqref{eq:contained}. From all rows subtract those contained in
$[1,j]$ and those in $[i,n]$, adding back those in $[i,j]$.
The remainder gives \eqref{eq:through}.
\end{proof}

\begin{figure}[!ht]
\centering
\input{figures/relations.tex}
\caption{Relations in the two orders of Section~\ref{sec:intro}.
Open ends use the current demand. A filled mark needs an extra slot.
Each internal site has one filled mark in both orders, but the two
marks belong to the same row only in $A$.}
\label{fig:relations}
\end{figure}

For example, order $A$ in Figure~\ref{fig:relations} has relations on positions
$\{1,2,4\}$ and $\{2,3\}$, while $B$ has relations on
$\{1,2,3\}$ and $\{2,3,4\}$. A relation occupies a slot even at an
intermediate site where its coefficient vanishes. In a direct sum
one may take separate minimum-span bases. Their union has the same
distinct-endpoint property. The counts depend only on interval ranks,
so choosing different bases at the individual sites does not change them.
\clearpage

\section{Executing a choice of intervals}\label{sec:execution}
\begin{lemma}\label{lem:implementation}
Select any collection of rows from Lemma~\ref{lem:end}, with at most
$b_t$ selected intervals satisfying $a<t<c$ at each site $t$.
A schedule reading only specified basis entries saves one read per
selected row relative to reading all $N$ entries.
\end{lemma}
\begin{proof}
For each selected row carry the sum of its terms already seen, with
their coefficients, from the first site up to the last. At site $t$
let $p$ rows pass strictly through and $e$ end there. The incoming
list has $p+e$ entries. Read all current basis entries except the $e$
distinct last positions. This uses
\[
 (p+e)+(h_t-e)=h_t+p\le h_t+b_t
\]
slots. Process the omitted entries in increasing scalar order. The
last coefficient in each row is invertible. Its earlier terms are
available in the carried sum and the current entries already known.
Replace that carried sum in place by the recovered entry. No further
slot is used.

Once the demand is served, add its contributions to the $p$ continuing
sums. Form the sums of newly starting rows from this site's basis.
There are at most $h_t$ such rows, with distinct first positions.
Their within-site coefficient vectors have distinct leading entries
and extend to a basis. Thus even an invertible change of the current
basis followed by deletions suffices. The resulting list of $p$ continuing sums and the newly
started sums fits the present site. These are precisely the incoming
entries counted at the next site, so a decrease in capacity is harmless. At the last site it is empty.
\end{proof}

\begin{proposition}[Interval formula]\label{prop:interval}
For $T\subseteq\cI$ let $\mathcal J(T)$ be the intervals between
successive members of $\{1,n\}\cup T$, including both endpoints.
Then
\begin{equation}\label{eq:interval}
 C(b)=\max_{T\subseteq\cI}
 \left(\sum_{[i,j]\in\mathcal J(T)}r(i,j)-\sum_{t\in T}s_t\right).
\end{equation}
This value still holds if arbitrary linear forms may be read.
\end{proposition}
\begin{proof}
For a fixed $T$, the first segment starts empty. Each later segment
$[i,j]$ starts at the instant $D_i$ is served, with at most $s_i$
values. The inherited forms and subsequent reads through the service of
$D_j$ must span $V_{ij}$. Indeed, a missing form could be separated
from their span by a functional. The reads counted in distinct
segments are disjoint. This gives the lower bound even with arbitrary
linear reads. With an empty $T$ this gives $C(b)\ge R$.

For the upper bound let $A$ be the incidence matrix of strict interiors,
with sites as rows and relations as columns. Specifically,
$A_{t,\alpha}=1$ if the endpoints of row $\alpha$ satisfy
$a<t<c$, and zero otherwise. A column of zeros is allowed and gives
a saving without occupying any extra slot. The maximum saving in
Lemma~\ref{lem:implementation} is the integer version of the first of
the two dual programs below.
\begin{align*}
 &\max\ \one^\top x\quad &&Ax\le b,\quad 0\le x\le\one,\\
 &\min\ b^\top y+\one^\top z\quad &&
 A^\top y+z\ge\one,\quad y,z\ge0 .
\end{align*}
\clearpage
Both optima can be taken integral. Each column of $A$ has consecutive
ones, also after restricting the rows. In any square submatrix subtract
each preceding row from the next, working upwards. Each column now
has at most one $+1$ and at most one $-1$. Expand along a column
with at most one nonzero entry, or add all the rows to get zero if every
column has two. Induction gives determinants in $\{0,\pm1\}$. This property
survives transposition and adjoining signed unit rows or columns.
The vertex equations therefore have integer solutions for integral
right hand sides. The primal is bounded and feasible. In the dual we
may cap each variable at one. Linear programming duality gives the
same optimum in both programs.

An integral dual solution buys a set $T$ of sites at prices $b_t$
and pays one for each interval whose strict interior misses $T$.
The end sites never help. Each remaining interval is contained in
exactly one member of $\mathcal J(T)$, since $a<c$. By
\eqref{eq:contained} the optimal saving is
\[
 \min_T\left(\sum_{t\in T}b_t+
 \sum_{[i,j]\in\mathcal J(T)}
       \left(\sum_{t=i}^j h_t-r(i,j)\right)\right).
\]
The shared endpoints contribute their dimensions twice.
Subtracting this saving from $N$ gives \eqref{eq:interval}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
In a test at $S$, accumulate a basis between restrictions by reading
only new directions. Just before a restricted site $j$, compress the
available span $H$ to a basis of $H\cap D_j$. Complete it from the
specified basis of $D_j$ within $h_j$ slots. Thus a segment from a
restriction $i$ to the next $j$ costs $r(i,j)-h_i$ new reads.
This attains the segment bound. In particular, for $i<j$,
\begin{align*}
 \pin_i&=r(1,i)+r(i,n)-h_i,\\
 \pin_{ij}&=r(1,i)+r(i,j)+r(j,n)-h_i-h_j.
\end{align*}
Substitution gives \eqref{eq:K} in terms of the tests, including
$K_{ii}=\pin_i-R$. Its dimension expression follows from
$V_{1j}+V_{in}=V_{1n}$.

In the dual count, begin with $N-R$ relations. A set $T$ hits
$\sum_{i\in T} K_{ii}-\sum_{i\toT j}K_{ij}$ strict interiors.
Indeed a row hit $k>0$ times contributes $k-(k-1)=1$ because the
hits are consecutive in $T$. Substitution gives \eqref{eq:cost}.
Conversely, evaluate the cost function with all unrestricted extra
capacities sufficiently large, first without restrictions and then
with one or two. These values recover $R,K$.
\end{proof}

\smallhead{From restricted tests to arbitrary capacity.}
The same argument and \eqref{eq:interval} give the equivalent formula
\[
 C(b)=\max_{T\subseteq\cI}\left\{\pin(T)-\sum_{t\in T}b_t\right\}.
\]
This expression uses an apparently exponential family of tests.
Equation~\eqref{eq:cost} reduces it to tests at one or two sites.

\smallhead{Evaluation.}
Let $f_j$ be the maximum gain inside the braces in \eqref{eq:cost}
among sets ending at $j$. Then
\[
 f_j=K_{jj}-b_j+
 \max\bigl(\{0\}\cup\{f_i-K_{ij}:2\le i<j\}\bigr).
\]
Thus $C(b)=R+\max(\{0\}\cup\{f_j:j\in\cI\})$ is computable from
$R,K$ in $O(n^2)$ arithmetic operations and comparisons.
\clearpage

\section{What the cost function retains}\label{sec:records}
Set $K_{1j}=K_{in}=0$ whenever defined by \eqref{eq:K}.
Equation~\eqref{eq:through} gives the multiplicity of an interval
with endpoints $i-1$ and $j+1$ by taking two differences.
\begin{equation}\label{eq:mobius}
 m_{i-1,j+1}=K_{ij}-K_{i-1,j}-K_{i,j+1}+K_{i-1,j+1}
 \qquad(2\le i\le j<n).
\end{equation}
This recovers every interval with a nonempty strict interior. Locations
of adjacent repetitions need not be recoverable. For independent $x,y$,
the scalar lists $(x,x,y)$ and $(x,y,y)$ both cost two for every
profile, but the first two sites have different joint ranks.

\begin{corollary}[Reduction to repeated symbols]\label{cor:words}
There is a list of requests for independent symbols, possibly repeated,
with the same site dimensions, all the same interval ranks, and the
same read cost for every capacity profile.
\end{corollary}
\begin{proof}
Draw a directed edge between the first and last scalar positions of
each row. Distinct starts and distinct ends give disjoint increasing
paths including isolated vertices. Assign one independent symbol to
each path. No path visits a site twice. A consecutive block of sites
meets any path in a consecutive piece. Thus the number of symbols in
that block is its number of positions minus the number of edges it
contains. By \eqref{eq:contained} this is its original rank.
Apply Proposition~\ref{prop:interval}.
\end{proof}

\smallhead{Input records.}
For the code interpretation take $\kk=\F_q$. Evaluating every
specified basis on a uniform input gives a uniform word in a linear
code $\cC\le\prod_{t=1}^n\F_q^{h_t}$. Write $r(S)$ for its projection
dimension on a set of sites $S$, so $r([i,j])=r(i,j)$. Its cut value is
\[
 \lambda(S)=r(S)+r(S^c)-R.
\]
For the code tensor $T_{\cC}=\sum_{c\in\cC}\bigotimes_t e_{c_t}$,
the matrix rank across this cut is $q^{\lambda(S)}$ over any
coefficient field. Indeed, the two projected codes modulo the
subcodes supported on their respective sides are canonically
isomorphic by matching the two halves of each word. After deletion of zero rows and columns the matrix
has one disjoint all-ones block per matched coset. The subcode
supported on $S$ has dimension $R-r(S^c)$, giving the stated count.

With entropies in base $q$, joint entropy is projection dimension.
Write $P=[1,i-1]$, $B=[i,j]$, $F=[j+1,n]$ for blocks of the random
record. Expanding the entropies gives
\begin{align}
 K_{ij}&=I(P;F\mid B),\label{eq:cmi}\\
 \lambda(P)+\lambda(F)-\lambda(B)&=I(P;F)+I(P;F\mid B).\label{eq:sum}
\end{align}
Indeed the conditional term is $r(P\cup B)+r(B\cup F)-r(B)-R$.
Adding $I(P;F)=r(P)+r(F)-r(P\cup F)$ gives \eqref{eq:sum}. The
information quantities here refer to the classical distribution of
the input record. The next section shows why even the other cuts
cannot in general separate these two terms.
\clearpage
\section{All cuts can agree}\label{sec:cuts}
For a linear code of dimension $R$ and block lengths $h_t$, projection
of the orthogonal code gives
\begin{equation}\label{eq:dual}
 r^\perp(S)=\sum_{t\in S}h_t-R+r(S^c).
\end{equation}
Indeed its projected space annihilates exactly the original words
supported on $S$, restricted to those coordinates. This proves
$\lambda^\perp=\lambda$ and exchanges the two information terms
in \eqref{eq:sum}, an instance of information duality \cite{Kaced}.

In Section~\ref{sec:intro} the left records
$(x,z,z,x+z)$ and $(z',x'+z',x',z')$ have zero inner product for
every choice of the four binary inputs. Their two-dimensional codes
are orthogonal complements. Only the left codes are dualized. The
independent right coordinates make zero contribution to any cut
value and to $K$. Thus every cut rank agrees, yet $K_{23}=1$ for
$A$ and $0$ for $B$. In both cases $K_{22}=K_{33}=1$. Substitution
in Theorem~\ref{thm:recovery} proves the table on page~1.
For $i=2,j=3$, the pair $(I(P;F),I(P;F\mid B))$ is $(0,1)$
in $A$ and $(1,0)$ in $B$.

By the Gaussian cut formula \cite[Appendix A, Theorem A.1]{ATG},
the two input-record tensors have equal values for every ordinary
spectral system on a whole Euclidean flat, at every common placement
of their sites. This is the only assertion for which we use that
formula. The tensors here encode ordered input records. Both schedules
compute exactly the same labelled products.

\begin{proposition}[Isolating one pair]\label{prop:pair}
For each $2\le i<j\le n-1$ there are two orders of the same $n$
products with $h_t=2$ throughout, identical total rank, all cut ranks
and all one-site costs, for which the only different two-site cost
is $\pin_{ij}$.
\end{proposition}
\begin{proof}
Use the four products at $i-1,i,j,j+1$, in orders $A$ and $B$.
At each remaining site take a product of two fresh variables. These
give no relations. Both total ranks are $2n-2$, and \eqref{eq:dual}
on the four positions proves equality of cuts. Figure~\ref{fig:isolate}
shows the strict interiors. For $u\le v$, the difference
$K^A_{uv}-K^B_{uv}$ is
\[
 (\one_{u\ge i}-\one_{u\ge i+1})
 (\one_{v\le j}-\one_{v\le j-1})=\one_{u=i}\one_{v=j}.
\]
The two interiors in $A$ are $[i,j]$ and $[i+1,j-1]$, and
those in $B$ are $[i,j-1]$ and $[i+1,j]$. Counting which contain
$[u,v]$ gives the displayed difference. Theorem~\ref{thm:recovery}
now gives $\pin^A_{ij}=\pin^B_{ij}-1$ and equality elsewhere.
\end{proof}

\begin{figure}[!ht]
\centering
\input{figures/isolation.tex}
\caption{The two strict interiors in each order for $i=2$, $j=5$.
Only $A$ contains the full middle block in a single row. In general
the shorter interior in $A$ is empty if $j=i+1$.}
\label{fig:isolate}
\end{figure}
\clearpage

\section{How many further cost queries are needed?}\label{sec:queries}
Suppose the ordered list is hidden. The observer is given $n$, the
field, the widths $h_t$, the total rank $R$, every cut value $\lambda(S)$
and every one-site cost $\pin_i$. A query specifies any vector
$b\in\mathbb Z_{\ge0}^n$ and returns the single integer $C(b)$.
The goal is to determine the entire function $C$ exactly. The observer
may choose later queries from earlier answers. We count queries of a
deterministic procedure, with unrestricted computation.

\begin{theorem}[Exact worst case]\label{thm:oracle}
For fixed $n\ge4$, with no bound on the widths, the minimum worst-case
number of further queries is
\[
 m=\binom{n-2}{2}.
\]
The lower bound already holds over $\F_2$ with equal widths at all
sites.
\end{theorem}
\begin{proof}
The $m$ tests $\pin_{ij}$ with $i<j$ suffice by Theorem~\ref{thm:recovery}.
For the lower bound fix a positive integer $L$. For each internal
pair take $L$ independent copies of the construction of
Proposition~\ref{prop:pair}. At pair $i,j$ put $k_{ij}$ copies in
order $A$ and the remaining $L-k_{ij}$ in order $B$. At each site
take the direct sum of all the demands scheduled there. The choices
$0\le k_{ij}\le L$ are independent.

Every subset rank is additive over this direct sum. Consequently
$\lambda$, $K$ and the restricted tests $\pin_i,\pin_{ij}$ are
additive, by \eqref{eq:K} and the recovery theorem. All instances
therefore have the same given data. Relative to the choice with
every $k_{ij}=0$, the answer to test $\pin_{ij}$ decreases by exactly
$k_{ij}$. The family contains $(L+1)^m$ distinct functions. For instance, at
$n=7$ and $L=1$ there are ten independently chosen bits, all hidden
from the given data. For a general profile the copies compete for
the same slots. We make no additivity assumption for such a profile.

Each site has width $2Lm$, and every answer lies between the total
rank $(2n-2)Lm$ and the cost $2nLm$ of reading all the entries.
A decision tree of depth $d$ has at most $(2Lm+1)^d$ leaves, even if
the capacity profiles depend on the preceding answers. Distinct cost
functions must reach different leaves, so
\[
 d\ge \frac{m\log(L+1)}{\log(2Lm+1)}.
\]
For fixed $n$ the right side tends to $m$. More explicitly, take any
integer $L>(2m+1)^{m-1}$. Then
\[
 (2Lm+1)^{m-1}\le (2m+1)^{m-1}L^{m-1}<L^m<(L+1)^m.
\]
Hence $d\ge m$.
\end{proof}

\smallhead{Two different quantifiers.}
Proposition~\ref{prop:pair} rules out deleting a prescribed pair from
a universal nonadaptive menu consisting of one-site and two-site
tests. Theorem~\ref{thm:oracle} allows arbitrary queries, even adaptive ones. Its
construction uses growing width to make many choices simultaneously.
If the demand table itself is supplied, equation~\eqref{eq:K} computes
the data directly without any oracle.
\clearpage

\section{Bounded width permits adaptive recovery}\label{sec:bounded}
In the same query model, the distinction just made has a quantitative
consequence. A bound on the number of new relations starting at a
site limits the number of changes in a row difference of $K$.

\begin{theorem}[Adaptive bound]\label{thm:bounded}
With the one-site costs and total rank given, the cost function can
be recovered using only two-site tests, with at most
\[
 \min\left\{\binom{n-2}{2},\
   \sum_{i=2}^{n-2}h_{i-1}\left\lceil\log_2(n-i)\right\rceil\right\}
\]
further queries for $n\ge4$. No cut data are needed.
\end{theorem}
\begin{proof}
Process rows in increasing order, starting with the zero row $K_{1j}$.
The diagonal is known. For $i\le j\le n-1$ set
\[
 F_i(j)=K_{ij}-K_{i-1,j}
       =\#\{[a,c]:a=i-1,\ c>j\}.
\]
The equality follows from \eqref{eq:through}. In particular $F_i$
is nonincreasing, and $F_i(i)\le h_{i-1}$ by distinct scalar starts.
The entire preceding row is already known. Each evaluation of
$F_i(j)$ with $j>i$ thus requires at most one new test $\pin_{ij}$.

For each integer $\ell$ from $1$ to $F_i(i)$, locate the last
$j$ with $F_i(j)\ge\ell$. There are $n-i$ possible positions, from
$i$ to $n-1$. Binary search takes at most $\lceil\log_2(n-i)\rceil$
comparisons. Count the recovered positions at or beyond each $j$,
including multiplicities, to recover $F_i(j)$ and hence the row.
The final row consists only of its diagonal. One may instead use
the full menu if it is smaller.
\end{proof}

\begin{figure}[!ht]
\centering
\input{figures/levels.tex}
\caption{A row difference for three relations starting at site $i-1$
and ending at $i+2,i+2,i+5$. The repeated endpoint contributes two
levels with the same last position. Squares mark these last
positions. This example uses $h_{i-1}\ge3$.}
\label{fig:levels}
\end{figure}

For example, if every site is a single two-factor gate, then
$h_t=2$. At $n=32$ the full menu has 435 pairs, whereas the sum in
Theorem~\ref{thm:bounded} is 238. The bound is $O(n\log n)$ at fixed
maximum width. The exact adaptive worst case at width two remains
open here.

In particular, the isolated pair in Proposition~\ref{prop:pair} can
depend on the list. Although each pair must occur in a universal
fixed menu of pair tests, an adaptive search need only follow the
changes consistent with the answers already obtained.
\clearpage
\section{Relation to earlier work and scope}
An earlier problem \cite[Section 1]{Yuan} asks which space of linear
measurements to retain before a request is revealed. Here the entire
sequence is known during execution. The uncertainty in
Section~\ref{sec:queries} belongs to a separate observer who sees costs
but does not see the demands.

Kschischang and Sorokine \cite{KS} studied trellises of block codes.
Forney \cite[Theorems 3--5]{Forney} describes shortest bases and the
dimensions of minimal state and transition spaces. We apply the basis
construction to the space of \emph{relations} among requested entries.
For consecutive scalar columns, the encoding of interval ranks by an
upper triangular partial permutation is also classical
\cite[Section 1.1]{KL}. Our cost function recovers the multiplicities
after grouping positions by site and removing intervals with empty
strict interior.

The strict interior also occurs in paging, where a page can be
evicted between consecutive requests \cite[Section 2.1]{BBN}.
The linear setting allows the object carried through an interval
to change at each site. Lemma~\ref{lem:implementation} and the
segment bound show that this freedom leads to exactly the stated
interval optimization. The results concern fixed orders and scalar
access to the specified forms. Reading only raw input coordinates,
computing products in a different order, or charging for the linear
operations changes the problem.

\ReadCredits

\end{document}

%% file: governance.tex
\newcommand{\ReadClassification}{%
 \noindent{\small\textit{Mathematics Subject Classification (2020).}
 Primary 68Q25. Secondary 68R05, 94A17, 94B05.}}
\newcommand{\ReadCredits}{%
 \section*{Classification and contributions}
 \noindent\textit{arXiv subject classes.} Primary math.CO (Combinatorics).
 Secondary cs.IT (Information Theory).

 \smallskip
 \noindent\textit{Keywords.} Linear computations, limited memory, interval
 ranks, query complexity, linear codes.

 \smallskip
 \noindent\textit{Contributor.} Mingli Yuan
 (\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}).

 \smallskip
 \noindent\textit{Contributions and use of AI.}
 Mingli Yuan proposed studying how a moving observer can reuse and
 discard linear information during multiplication, and how this relates
 to arithmetic tensor geometry. In dialogue with Yuan, OpenAI's
 ChatGPT and Codex developed the ordered model, recovery formula,
 examples, proofs and query bounds, and prepared the text, figures
 and computational checks. The text was primarily AI-generated.
 The proofs do not rely on those checks.}

%% file: figures/relations.tex
\begingroup%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{A44924}%
\definecolor{Ink}{HTML}{213748}%
\definecolor{Guide}{HTML}{B4C4CD}%
\begin{tikzpicture}[x=1mm,y=1mm, every node/.style={inner sep=0pt,font=\small,text=Ink}]
\foreach \offset/\name/\col in {0/A/Sea,78/B/Clay}{
  \begin{scope}[xshift=\offset mm]
    \node[anchor=west,font=\small\bfseries,text=\col] at (1,32) {Order \name};
    \foreach \k in {1,...,4}{
      \draw[Guide,line width=.35pt,dashed] ({9+14*\k},1) -- ++(0,23);
      \node at ({9+14*\k},27) {$\k$};
    }
    \draw[Guide,line width=.38pt] (1,23.1) -- (69,23.1);
  \end{scope}
}
\foreach \offset/\y/\a/\c/\col in {0/16/1/4/Sea,0/5/2/3/Sea,78/16/1/3/Clay,78/5/2/4/Clay}{
 \begin{scope}[xshift=\offset mm]
  \node[anchor=west,text=\col] at (1,\y) {$[\a,\c]$};
  \draw[\col,line width=1.0pt] ({9+14*\a},\y)--({9+14*\c},\y);
  \foreach \k in {\a,\c}{\draw[draw=\col,fill=white,line width=.85pt] ({9+14*\k},\y) circle(1.4);}
  \foreach \k in {1,...,4}{
    \ifnum\k>\a\relax\ifnum\k<\c\relax
      \fill[\col] ({9+14*\k-1.45},\y-1.45) rectangle ++(2.9,2.9);
    \fi\fi
  }
 \end{scope}
}
\end{tikzpicture}%
\endgroup%

%% file: figures/isolation.tex
\begingroup%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{A44924}%
\definecolor{Ink}{HTML}{213748}%
\definecolor{Guide}{HTML}{B4C4CD}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={text=Ink,inner sep=0pt,font=\small}]
\foreach \offset/\name/\col in {0/A/Sea,78/B/Clay}{
 \begin{scope}[xshift=\offset mm]
 \node[text=\col,anchor=west,font=\small\bfseries] at (0,20) {Order \name};
 \foreach \k in {2,...,5}{
    \node at ({14+10*\k},20) {$\k$};
    \foreach \y in {3,11}{\draw[Guide,fill=Guide!9,line width=.35pt] ({10+10*\k},\y-2.8) rectangle ++(8,5.6);}
 }
 \end{scope}
}
\foreach \offset/\y/\a/\c/\col in {0/11/2/5/Sea,0/3/3/4/Sea,78/11/2/4/Clay,78/3/3/5/Clay}{
 \begin{scope}[xshift=\offset mm]
  \node[anchor=west,text=\col] at (0,\y) {$[\a,\c]$};
  \foreach \k in {\a,...,\c}{\fill[\col] ({10+10*\k},\y-2.8) rectangle ++(8,5.6);}
 \end{scope}
}
\end{tikzpicture}%
\endgroup%

%% file: figures/levels.tex
\begingroup%
\definecolor{Sea}{HTML}{126172}%
\definecolor{Clay}{HTML}{A44924}%
\definecolor{Ink}{HTML}{213748}%
\definecolor{Guide}{HTML}{B4C4CD}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={text=Ink,inner sep=0pt,font=\small}]
\node at (8,35) {Level};
\node at (129,35) {Last position};
\foreach \x/\lab in {26/i,40/i+1,54/i+2,68/i+3,82/i+4,96/i+5}{
 \node at (\x,35) {$\lab$};
 \draw[Guide,dashed,line width=.4pt] (\x,5) -- (\x,30);
}
\foreach \y/\lev/\last/\lab in {26/3/40/i+1,17/2/40/i+1,8/1/82/i+4}{
 \node at (8,\y) {$\ell=\lev$};
 \draw[Sea!13,line width=5mm,line cap=round] (26,\y)--(\last,\y);
 \foreach \x in {26,40,54,68,82,96}{
    \ifnum\x<\last\relax\fill[Sea] (\x,\y) circle(1.1);
    \else\ifnum\x=\last\relax\fill[Clay] (\x-1.5,\y-1.5) rectangle ++(3,3);
    \else\draw[Guide,fill=white,line width=.6pt] (\x,\y) circle(.95);\fi\fi
 }
 \node[text=Clay] at (129,\y) {$\lab$};
}
\draw[Guide,line width=.4pt] (0,2.7) --(144,2.7);
\node at (8,-1.6) {$F_i(j)$};
\foreach \x/\v in {26/3,40/3,54/1,68/1,82/1,96/0}{
 \node[text=Sea] at (\x,-1.6) {$\v$};
}
\end{tikzpicture}%
\endgroup%